\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=1.08in,vmargin=1.03in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Dini spaces and the range of primitive ideal spaces},pdfauthor={Xuyang Peng}]{hyperref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Cs}{\ensuremath{C^*}}
\newcommand{\Op}{\mathcal O}
\newcommand{\Id}{\mathcal I}
\newcommand{\co}{\mathrm C_0}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\K}{\mathcal K}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\KK}{\mathrm{KK}}

\newcommand{\gen}[2]{\langle #1\rangle_{#2}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Prim}{Prim}
\DeclareMathOperator{\Prime}{Prime}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\ev}{ev}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.1cm}Dini spaces and the range of primitive ideal spaces}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that the primitive ideal spaces of separable nuclear \Cs-algebras
are exactly the second-countable, locally quasi-compact, sober $T_0$ spaces.
These are also the primitive ideal spaces of all separable \Cs-algebras.
The topological step constructs a continuous open surjection onto each such
space $X$ from a locally compact Polish space of dimension at most one.
We give a direct operator-algebraic realization that also embeds any
separable continuous $X$-algebra into a tight one by a $\KK(X)$-equivalence
with an equivariant conditional expectation. The embedding and retraction
can intertwine compatible actions of any second-countable locally compact
group. The proof realizes maps of
ideal lattices by completely positive contractions through commutative AF
algebras. At density at most $\aleph_1$ we determine the range of prime
ideal spaces and show that any prescribed set of at most $\aleph_1$ points
can be made primitive simultaneously.
\end{abstract}

\section{Introduction}

Which spaces occur as the primitive ideal space of a separable
\Cs-algebra? The classical necessary conditions involve countability,
local compactness without separation, and the existence of generic
points. The difficulty in reversing them is already visible at the level
of compact neighbourhoods. Two compact saturated sets can have a
noncompact intersection. For example, double the limit point of a
convergent sequence, giving each copy the usual cofinite neighbourhoods
in its own convergent sequence. The two compact open sequences meet
in an infinite discrete space. In particular taking the minimum of
their characteristic functions loses compactness of positive levels.

We call a space \emph{Dini} if it is second-countable, locally
quasi-compact, sober and $T_0$. Throughout, compactness means the
finite-subcover property. Local quasi-compactness means that every point
has a neighbourhood base of compact sets. A space is sober if each
nonempty irreducible closed set is the closure of a unique point.
We use the hull-kernel topology on primitive ideal spaces.

\begin{mainthm}\label{thm:range}
For a $T_0$ space $X$ the following are equivalent.
\begin{enumerate}
\item $X$ is Dini.
\item There is a continuous open surjection $\pi:P\to X$ from a locally
compact Polish space of covering dimension at most one.
\item $X$ is homeomorphic to $\Prim A$ for a separable nuclear
\Cs-algebra $A$.
\item $X$ is homeomorphic to $\Prim A$ for a separable \Cs-algebra $A$.
\end{enumerate}
In \textup{(ii)} one may arrange that $\co(P)$ is contractible over $X$.
For the open surjection alone, dimension zero suffices exactly when $X$
has a base of compact opens.
\end{mainthm}

This answers Kirchberg and R{\o}rdam \cite[Question 1.1]{KR},
Kirchberg \cite[Questions 1.6 and 5.1]{Kir06}, and both parts of
Schafhauser, Tikuisis and White \cite[Problem LXXI]{STW}.
In particular the entire closed ideal lattice of any separable
\Cs-algebra occurs for a separable nuclear algebra. The theorem also
completes a range question in classification. Tensoring with
$\Op_2\otimes\K$ preserves the ideal lattice, where $\K$ denotes the
compact operators on a separable infinite-dimensional Hilbert space.
By Kirchberg's $\Op_2$-stable classification
\cite[Theorem 6.13]{GabeO2}, the Dini spaces up to homeomorphism
therefore parametrize the stable separable nuclear $\Op_2$-absorbing
algebras up to isomorphism. As in Pagliero's lifting theorem for
actions on primitive spaces \cite[Theorem A]{Pag},
every continuous action of a second-countable locally compact group
on a Dini space lifts to a point-norm continuous action on its
representative in this class. We give a direct construction that also
works with a prescribed algebra over $X$.

\subsection*{The topological problem}
Harnisch and Kirchberg \cite[Definition 1.1, Theorem 1.4 and Appendix A]{HK}
reduce nuclear realization to finding a locally compact Polish space $P$
and an embedding $\Op(X)\hookrightarrow\Op(P)$ preserving all joins and
meets. Here $\Op(X)$ denotes the open sets in $X$, and the meet of a
family is the interior of its intersection. An open continuous
surjection supplies such an embedding by inverse image. One can already
map a Polish space openly and continuously onto any nonempty Dini space
\cite{deBrecht,HK}. The standard source, Baire space, is nowhere locally
compact. Ioffe and Kirchberg obtained nuclear realization for coherent
spaces, where intersections of two compact saturated sets are compact
\cite[Corollary 1.2]{Tokyo}. For general Dini spaces Kirchberg
\cite{Kir13} described a factorization using a coherent auxiliary
space. His slides \cite[slides 6 and 11]{Aber} already give dimension
one as an upper bound for the multiplier construction and for the
parameter in the lattice criterion. Here the dimension bound holds
for an actual open surjection with a contraction over the base.

Our construction uses a tree of lower semicontinuous functions with
compact positive superlevels. At a fixed level of one function we can
test a finite cover before choosing the children. An infinite branch
carries a second coordinate, a positive height. The height can be
decreased in a prescribed neighbourhood by more than the total error
in all subsequent refinements. This gives a local lifting procedure.
To lift a specified point exactly, we arrange additional refinements
over compact sets \emph{inside} open intersections. These refinements
allow one branch at a fixed height to enter every neighbourhood of
the specified point. Scaling the height gives the contraction in
Theorem~\ref{thm:range}.

\subsection*{Keeping an algebra over the space}
Write $\Id(A)$ for the closed two-sided ideals of $A$.
An algebra over $X$ has an action $U\mapsto A(U)$ from $\Op(X)$ to
$\Id(A)$ preserving arbitrary joins and finite meets, including the
empty ones. Equivalently for sober $X$, it has a continuous structure
map $\Prim A\to X$ \cite{MN}. We call the action \emph{continuous}
when it preserves arbitrary meets as well, and \emph{tight} when it
is an order isomorphism. A map is $X$-equivariant if it takes the
ideal for each open set into the corresponding ideal.
We write $\gen{S}{A}$ for the ideal generated by a subset $S$.

\begin{mainthm}\label{thm:tight}
Let $X$ be Dini and let $A$ be a separable continuous $X$-algebra.
There exist a separable tight $X$-algebra $T$ and an equivariant
embedding $j:A\to T$ with an equivariant completely positive contractive
retraction. The class of $j$ is invertible in $\KK(X)$, and
\[
 j^{-1}(T(U))=A(U),\qquad
 \gen{j(I)}{T}=T\bigl(\textstyle\bigwedge\{V:I\subseteq A(V)\}\bigr)
 \quad (I\in\Id(A)).
\]
Exactness and nuclearity each hold for $T$ if and only if they hold for
$A$. If the action on $A$ is injective, $j$ may be taken nondegenerate.
\end{mainthm}

The embedding and retraction can also intertwine given actions of
a second-countable locally compact group, as shown in
Proposition~\ref{prop:actions}. For a one-point base and unital
input, Kumjian \cite[Introduction and Theorem 2.8]{Kumjian} used
a correspondence from a faithful essential representation on a
separable Hilbert space to obtain a simple purely infinite algebra
with a $\KK$-equivalent coefficient inclusion. For actions on
separable algebras, Meyer \cite[Theorem 2.1]{Meyer} constructs a
simple stable purely infinite model up to $\KK^G$-equivalence.
Gabe and Szab\'o \cite[Theorem 3.13]{GS} obtain an amenable,
isometrically shift-absorbing model for amenable actions on
separable nuclear algebras. Our construction keeps the prescribed
base $X$ and the conditional expectation.

For nuclear input Theorem~\ref{thm:tight} gives a stable nuclear $\Op_\infty$-absorbing
tight representative, unique up to $X$-isomorphism in the given
$\KK(X)$-class. Meyer and Nest \cite[Theorem 5.3]{MN} prove existence
of a stable purely infinite nuclear tight representative for every
separable nuclear algebra over a finite space. We show that existence
for \emph{all} ordinary separable nuclear algebras over a Dini space
holds precisely for Alexandrov spaces. A scalar algebra supported at a
point without a least neighbourhood detects the obstruction.

We give a direct proof of Theorem~\ref{thm:range} through
Theorem~\ref{thm:tight} with $A=0$. For a given complete sublattice
of $\Op(P)$, Kirchberg \cite[slides 11--12, Theorem (6)]{Toronto}
announced the Toeplitz realization with coefficient algebra
$\co(P,\K)$ and the equivariance of the Pimsner construction over
the space of prime elements. We treat arbitrary separable coefficients
and construct the required sublattice for every Dini base. Here
the coefficient algebra is $A\oplus\co(P)$. The open map places the
desired ideals in its ideal lattice as a complete sublattice. A
completely positive map encodes the least majorant in this sublattice.
Infinitely many copies of the ordinary module give a short test for
ideals in every invariant quotient. A rotation on the vacuum summand
gives the relative $\KK$-equivalence.

\subsection*{Maps and uncountable spectra}
Two parts of the construction have separate applications.

\begin{mainthm}\label{thm:positive}
Let $A$ be separable and let $B$ be any \Cs-algebra.
A map $\Phi:\Id(A)\to\Id(B)$ has the form
$I\mapsto\gen{\phi(I)}{B}$ for a completely positive contraction
$\phi:A\to B$ if and only if it preserves arbitrary joins and each
$\Phi(I)$ is generated as an ideal by a single positive element.
One can choose $\phi$ to factor by completely positive contractions
through a separable commutative AF algebra.
\end{mainthm}

The generator condition is automatic for separable $B$.
Kirchberg \cite[slides 7--10 and 22]{Aber} announced Abelian
factorization for stable separable algebras and multiplier realizations of
lower semicontinuous actions. Gabe \cite[Proposition 5.5 and Remark 5.6]{GabeO2}
realized arbitrary join maps for separable nuclear targets using a
commutative factorization. His homomorphism theorem
\cite[Theorem 14.1]{GabeInf} treats separable exact sources and
$\Op_\infty$-absorbing targets for maps preserving compact containment.
Our proof of Theorem~\ref{thm:positive} uses positive decompositions
along trees in the pure state space. It gives a zero-dimensional
intermediate spectrum and the stated criterion for general targets.
We apply it to the comparison of $\KK(X)$ and $E(X)$ in
Section~\ref{sec:cp}.

In the nonseparable case the ideal lattice recovers the space
$\Prime A$ of proper prime ideals. This space may strictly contain
$\Prim A$ \cite{Weaver,AT}. Recall that a space has countable
$\pi$-weight if there is a countable family of nonempty opens such that
every nonempty open contains a member.

\begin{mainthm}\label{thm:omega}
The prime ideal spaces of \Cs-algebras of density at most $\aleph_1$
are exactly the locally quasi-compact sober $T_0$ spaces of weight at
most $\aleph_1$. For any such space $X$ and any $S\subseteq X$ of
cardinality at most $\aleph_1$, there is a nuclear realization
$\Prime A\cong X$ of density at most $\aleph_1$ in which every point of
$S$ is primitive. Every point whose closure has countable $\pi$-weight
is automatically primitive.
\end{mainthm}

Thus one obtains the full primitive space $X$ whenever at most
$\aleph_1$ point closures have uncountable $\pi$-weight. This includes
first-countable spaces and spaces of cardinality at most $\aleph_1$
under the hypotheses of Theorem~\ref{thm:omega}. The proof builds
countably based continuous frames and lifts their inclusions using
\cite[Theorem 6.1]{GabeO2}. To prescribe primitive points we extend
states to pure states with specified kernels at each successor stage.
The open surjection of Theorem~\ref{thm:range} supplies parameters
over every point for this step.

\section{An open resolution of a Dini space}\label{sec:open}

Write $x\preceq y$ if every open neighbourhood of $x$ contains $y$.
The saturation $\uparrow L$ of a subset $L$ is its upward closure,
equivalently the intersection of all open sets containing it. Saturation
preserves compactness. We assume in the construction that $X$ is
nonempty. The empty space has the empty resolution and is realized
by the zero algebra.

\subsection{Functions with compact levels}

For $f:X\to[0,1]$ put $K_f(t)=\{x:f(x)\ge t\}$. We use Dini functions
in the form of \cite{Kir06,HK}, namely lower semicontinuous functions
for which $K_f(t)$ is compact for $t>0$. These sets are saturated.

\begin{lemma}\label{lem:bump}
For $x\in U$ open there is a Dini function $b$ equal to one on a
neighbourhood of $x$ and zero off $U$.
\end{lemma}
\begin{proof}
First recall the filtered intersection property of sober spaces.
If a nonempty downward filtered family of compact saturated sets has
intersection contained in an open $V$, one member is contained in $V$.
Indeed, otherwise there is a minimal closed subset $F$ of $X\setminus V$
meeting every member. For the use of Zorn's lemma, intersect a descending
chain with each compact member separately. If $F$ were the union of
two proper closed subsets, each would miss some member and then $F$
would miss a common refinement. Hence $F=\cl{\{z\}}$ by sobriety.
Every saturated set meeting $F$ contains $z$, a contradiction.
Applying the property to the union of an open cover shows that the
filtered intersection is compact.

Whenever $L$ is compact inside an open $W$, finitely many compact
saturated neighbourhoods give a compact saturated $K$ with
$L\subseteq\intr K\subseteq K\subseteq W$. Choose compact saturated
neighbourhoods $K_1\subseteq\intr K_0$ of $x$ with $K_0\subseteq U$.
Insert successive midpoints to obtain compact saturated $K_s$ at
dyadic indices in $[0,1]$ with $K_s\subseteq\intr K_t$ for $s>t$.
Let $b(y)=\sup(\{s:y\in K_s\}\cup\{0\})$. For $0\le t<1$ the set
$\{b>t\}$ is the union of the interiors of $K_s$ for $s>t$.
For $0<t\le1$ the set $K_b(t)$ is the intersection of $K_s$ for
$s<t$. The filtered intersection property applies.
\end{proof}

Fix a countable base $\mathcal B$ of nonempty opens. A test consists
of a rational $q\in(0,1)$ and a finite list $\mathcal U$ from
$\mathcal B$. Its function is to force a choice of a single member
of a cover along each surviving branch.

\begin{lemma}\label{lem:children}
Given a Dini function $f$, a test $(q,\mathcal U)$ and $\epsilon>0$,
there are finitely many Dini functions $h$, at least one, with
\begin{equation}\label{eq:approx}
 0\le h\le f,\qquad f-\epsilon\le\max_h h.
\end{equation}
They can be chosen to satisfy
\begin{equation}\label{eq:test}
 K_f(q)\subseteq\bigcup\mathcal U
 \quad\Longrightarrow\quad
 \text{each }K_h(q)\text{ is empty or contained in one }U\in\mathcal U.
\end{equation}
\end{lemma}
\begin{proof}
Include the zero function. Choose $\delta=1/m$ with $2\delta<\epsilon$.
For each $1\le j<m$ and each $x\in K_f((j+1)\delta)$ start with the
neighbourhood $\{f>j\delta\}$. If the premise of \eqref{eq:test}
holds and $j\delta\ge q$, intersect the neighbourhood with a member
of $\mathcal U$ containing $x$. Use Lemma~\ref{lem:bump} there and
take $h=j\delta b$. Its positive set lies in the chosen neighbourhood,
so $h\le f$ and \eqref{eq:test} holds. The interiors of the plateaux
cover the compact level $K_f((j+1)\delta)$. Keep a finite subcover at
each $j$. For $f(x)\ge2\delta$ use $j=\lfloor f(x)/\delta\rfloor-1$,
and for $f(x)<2\delta$ use the zero function.
\end{proof}

\subsection{The forest and the extra refinements}

For each $B\in\mathcal B$ choose countably many bumps as in
Lemma~\ref{lem:bump}, zero off $B$, whose open plateaux cover $B$.
This uses second countability. These functions are the roots of a
forest. Repeat every test infinitely often in a sequence indexed by
$n\ge0$. At a vertex $v$ of depth $n$ apply Lemma~\ref{lem:children}
to its function $f_v$ with the $n$-th test and error
\[
 \epsilon_n=2^{-n-3},\qquad e_n=\sum_{k\ge n}\epsilon_k=2^{-n-2}.
\]
Use the resulting functions as children. We will also add finitely
many children subject to $h\le f_v$ and \eqref{eq:test}.

The maximum in \eqref{eq:approx} lets one follow a specified $x$
while retaining a positive height. For an exact lift we must also
visit arbitrarily small neighbourhoods of $x$. The next requirement
allows us to do both with the same height.

\begin{lemma}\label{lem:force}
The forest may be constructed with the following property.
If $s\in(0,1)$ is rational, $v$ has depth $n$, $x\in B\in\mathcal B$
and $f_v(x)>s+e_n$, there is a strict descendant $w$ of $v$ with
\begin{equation}\label{eq:force}
 f_w(x)>s+e_{|w|},\qquad \{f_w>0\}\subseteq B.
\end{equation}
Here $|w|$ is the depth of $w$.
\end{lemma}
\begin{proof}
For each triple $(v,s,B)$ cover the open set $B\cap\{f_v>s+e_n\}$
by countably many compact sets $L$ contained in it, using compact
neighbourhoods and Lindel\"ofness. Assign a later refinement stage
to each such $L$. To do this before the forest is complete, address
each vertex by the index of its root and the successive child indices.
Enumerate all possible addresses, rational heights, basic opens and
compact-set indices together, assigning distinct stages $m\ge n$ in
that enumeration. At stage $m$ the address of depth $n$ is already
decided. Skip unused requests.

Fix a scheduled $L$. For each $x\in L$ there is a descendant $u$ at
depth $m$ with $f_u(x)>s+e_m$, obtained by following
\eqref{eq:approx} from $v$ and using $e_k=\epsilon_k+e_{k+1}$.
Allow $u=v$ when $m=n$. Take
\[
 s+e_{m+1}<c<f_u(x).
\]
Choose a bump at $x$ in $B\cap\{f_u>c\}$. As in
Lemma~\ref{lem:children}, if the current cover test at $u$ has true
premise and $c\ge q$, first shrink this open set by one member of
the list containing $x$. The child $h=cb$ then satisfies the current
test and is bounded by $f_u$. Its strict superlevel at $s+e_{m+1}$
is a neighbourhood of $x$. By compactness of $L$, finitely many of
these additions, in total over the vertices $u$, suffice. This
settles the request for all $x\in L$.
\end{proof}

The two finite selections use compactness in different ways. The first
uses a level of a single function. The second works on compact pieces
of an open set and may use different vertices at a common depth.
In particular we never take the minimum of two Dini functions.

\subsection{Decoding branches}

Let $D$ be the disjoint sum of the branch spaces of the rooted trees.
Each branch space is a closed subspace of the product of its finite
levels. Thus $D$ is zero-dimensional, locally compact and Polish.
Write $\alpha_n$ for the depth-$n$ vertex of $\alpha$, and $[v]$ for
the clopen cylinder of branches through $v$. Put
\[
 P=\{(\alpha,r)\in D\times(0,1]:
            r\le\sup_X f_{\alpha_n}\text{ for every }n\}.
\]
This is relatively closed since each bound is locally constant in
$\alpha$. Hence $P$ is locally compact Polish and has covering dimension
at most one by the product theorem for metrizable spaces.

For $p=(\alpha,r)\in P$ let $\F_p$ consist of all opens $U$ such that
\begin{equation}\label{eq:witness}
 K_{f_{\alpha_n}}(q)\subseteq U
 \quad\text{for some }n\ge0,\quad q\in\mathbb Q,\quad 0<q<r.
\end{equation}
Every witnessing set is nonempty. Increasing both depth and test height
shrinks these sets, so $\F_p$ is a proper filter.

\begin{lemma}\label{lem:decode}
There is a unique continuous map $\pi:P\to X$ for which $\F_p$
is the neighbourhood filter of $\pi(p)$ among opens. Moreover,
\[
 f_{\alpha_n}(x)\ge r\ \text{for every }n
 \quad\Longrightarrow\quad \pi(\alpha,r)\preceq x.
\]
\end{lemma}
\begin{proof}
Suppose a union of opens belongs to $\F_p$. Cover its compact witness
in \eqref{eq:witness} by a finite list of basic opens each contained
in a member of the union. At some depth $m\ge n$ the same rational
$q$ and this very list are tested. The parent level is still covered,
so the nonempty child level at depth $m+1$ lies in a single member
of the list. This proves complete primeness.

For completeness, the union of the opens outside $\F_p$ is outside
$\F_p$ by complete primeness. Its closed complement is nonempty,
and the opens meeting it are precisely those in $\F_p$. It is
irreducible by the filter property. Sobriety gives a unique generic
point $\pi(p)$. Each witness in \eqref{eq:witness} works throughout
$P\cap([\alpha_n]\times(q,1])$, giving continuity. Under the last
hypothesis in the lemma every witness contains $x$.
\end{proof}

\begin{lemma}\label{lem:lift}
If $s\in(0,1)$ is rational and $f_v(x)>s+e_{|v|}$, some branch
$\beta$ through $v$ satisfies $(\beta,s)\in P$ and $\pi(\beta,s)=x$.
\end{lemma}
\begin{proof}
List a neighbourhood base of $x$ from $\mathcal B$, with repetitions
if necessary. Starting at $v$, apply Lemma~\ref{lem:force} successively
to this list, always using the same $s$. The strict descendants trace
a branch $\beta$. By monotonicity $f_{\beta_k}(x)\ge s$ at every
depth, including the intermediate vertices. Thus $(\beta,s)\in P$
and $\pi(\beta,s)\preceq x$. At every chosen descendant even the
positive set lies in the requested neighbourhood. By
\eqref{eq:witness} this neighbourhood contains $\pi(\beta,s)$.
The reverse specialization follows, giving equality by $T_0$.
\end{proof}

For surjectivity use a root equal to one at $x$ and $s=1/2$.
For openness take $(\alpha,r)\in W$ open in $P$. Choose a relative
product neighbourhood inside $W$ determined by a prefix and an interval.
Choose a rational $s<r$ in the interval. Extend the prefix along
$\alpha$ to depth $n$ with $s+e_n<r$. Then
\[
 \pi(\alpha,r)\ \in\ \{x:f_{\alpha_n}(x)>s+e_n\}
 \ \subseteq\ \pi(W).
\]
The first inclusion uses a test height strictly between $s+e_n$ and $r$
in \eqref{eq:witness}. The second uses Lemma~\ref{lem:lift}. This
proves openness also at the top of a vertical interval of $P$.

\subsection{The contraction and the dimension bound}

On $\co(P)$ set $H_0=0$ and
\[
 (H_t a)(\alpha,r)=a(\alpha,tr)\qquad(0<t\le1).
\]
The argument belongs to $P$, and the scaling map is proper for each
$t>0$. Indeed a compact target meets finitely many root components and
its heights are bounded below by a positive number. These bounds give a
compact set containing its closed preimage. Testing first on functions
of compact support gives point-norm continuity, including at zero.
By \eqref{eq:witness}, $\pi(\alpha,tr)\preceq\pi(\alpha,r)$, so $H_t$
preserves every $\co(\pi^{-1}U)$. This is the asserted contraction.

Conversely a continuous open surjection from a locally compact Polish
space passes second countability and compact neighbourhood bases to
its target. For each nonempty irreducible closed $F$ in the target,
the inverse image is Polish and maps openly onto $F$. The preimages
there of all nonempty members of a countable base of $F$ are dense open.
Baire's theorem gives a point mapping to a generic point of $F$.

A zero-dimensional locally compact Polish source has a base of compact
opens. Their images give such a base in the target. Conversely,
given a base of compact opens in $X$, choose a countable one by
Lindel\"ofness in each open set. Use a forest rooted at these nonempty
basic sets, with each vertex labelled by a nonempty compact open.
At each level test a finite list of basic opens, repeating every list
infinitely often. If the list covers a vertex, take a finite cover
of it by basic children subordinate to the list. Otherwise keep a copy
of the vertex as a child. In addition, schedule each pair consisting
of an earlier vertex $V$ and a basic $B\subseteq V$ at a later stage,
as in Lemma~\ref{lem:force}. The current descendants of $V$ cover $B$.
Cover $B$ by finitely many additional basic children, each inside $B$
and a current descendant, respecting its active cover test.
On the branch space the opens containing some vertex of a branch
form a completely prime filter by the same finite-cover argument.
The pair schedule lets a branch through $V$ follow a neighbourhood
base of any $x\in V$, using at each step a basic neighbourhood inside
both the current vertex and the next request. Thus every cylinder
maps onto its label. This gives the zero-dimensional open surjection.

We have proved the topological assertions in Theorem~\ref{thm:range}.
In particular the inverse image under $\pi$ preserves all meets:
if $W\subseteq P$ is open inside every $\pi^{-1}(U_i)$, then
$\pi(W)$ is open inside every $U_i$. Together with surjectivity
and preservation of unions this verifies the hypotheses of
\cite[Theorem 1.4]{HK}. That theorem realizes $X$ by a crossed product
of a separable inductive limit of type~I algebras by $\mathbb Z$,
which is nuclear by permanence. We next develop the direct realization.

\section{Positive maps with prescribed ideal images}\label{sec:cp}

For a completely positive map $\phi:A\to B$ put
$\Id(\phi)(I)=\gen{\phi(I)}{B}$. This map preserves arbitrary joins,
including the empty join, by continuity and linearity on sums of
ideals. If $A$ is separable, $\phi(I_+)$ is separable, so a sum of
a dense sequence of its elements with suitably small positive weights
generates $\Id(\phi)(I)$. This proves necessity in
Theorem~\ref{thm:positive}.

For sufficiency, our aim is to place a positive generator of $\Phi(I)$,
up to an arbitrarily small error, in the range of a positive map out
of a commutative algebra. Its spectrum will parametrize pure states
of $A$ which see $I$. The selection of states must also control every
other ideal. We do this by splitting the generator as we narrow the
choice of states.

\begin{lemma}\label{lem:split}
If $b\ge0$ belongs to a join of ideals $J_i$ of a \Cs-algebra,
then $b$ can be approximated in norm by finite sums of positive
elements from the $J_i$.
\end{lemma}
\begin{proof}
For two ideals $J_1,J_2$ let $e$ run over a positive contractive
approximate identity for $J_1$. In
\[
 b=b^{1/2}eb^{1/2}+b^{1/2}(1-e)b^{1/2}
\]
the first term is in $J_1$. In the quotient by $J_2$ the second term
tends to zero, since the image of $b^{1/2}$ lies in the image of $J_1$.
Cutting the second term down by its quotient norm gives a positive
element of $J_2$. Induct on finite sums, then approximate $b^{1/2}$
by elements of finite sums and take their squares $c^*c$.
\end{proof}

Let $S$ be the pure state space of $A$ in the weak star topology.
For separable $A$ it is Polish, and the kernel map
$\kappa:S\to\Prim A$ of the GNS representations is a continuous
open surjection \cite[Section 20]{STW}, \cite[proof of Lemma 5.2]{GabeO2}.
Indeed the pure states are the nonzero extreme points of the compact
metrizable quasi-state space. For $W\subseteq S$ open let $L(W)$ be
the ideal corresponding to $\kappa(W)$. Thus $L$ takes unions to
joins. For $J\in\Id(A)$ put
\[
 W_J=\{\omega:\omega|_J\ne0\}
     =\{\omega:J\nsubseteq\kappa(\omega)\}.
\]
The equality follows because an ideal acting nontrivially in an
irreducible representation acts nondegenerately. In particular
$L(W_J)=J$.

\begin{lemma}\label{lem:oneweight}
Let $\Phi$ preserve arbitrary joins. For $0\ne I\in\Id(A)$,
$b\in\Phi(I)_+$ and $\delta>0$, there are a nonempty compact
zero-dimensional metrizable $K$, a continuous $p:K\to W_I$ and
a positive map $R:C(K)\to B$ with
\begin{equation}\label{eq:support}
 \norm{R(1)-b}<\delta,\qquad
 R\bigl(\co(p^{-1}W_J)\bigr)\subseteq\Phi(J)
 \quad\text{for every }J\in\Id(A).
\end{equation}
\end{lemma}
\begin{proof}
Fix a complete compatible metric on $S$. The root of a finitely
branching tree is labelled by $(W_I,b)$. Each vertex $v$ carries a
nonempty open set $W_v$ and a positive weight $b_v\in\Phi(L(W_v))$.
At depth $n$ cover $W_v$ by nonempty opens of diameter below $2^{-n}$
whose closures are contained in $W_v$. The ideals obtained by applying
$\Phi L$ to this cover have join $\Phi(L(W_v))$.
By Lemma~\ref{lem:split} we may choose finitely many children per
vertex with labels of this type satisfying
\begin{equation}\label{eq:weightloss}
 \sum_{|v|=n}\left\|b_v-\sum_{w\text{ child of }v} b_w\right\|
      <2^{-n-2}\delta .
\end{equation}
A child of weight zero can always be added to avoid terminal vertices.
Only the weights have to be approximated, so a finite subcover of
$W_v$ is unnecessary.

Let $K$ be the compact branch space. The nested closed sets along a
branch have a unique common point by completeness and shrinking
diameters. This defines a continuous $p$ with $p([v])\subset W_v$.
For $f$ constant on cylinders of some level and $m$ at least that
level, put
\[
 R_m(f)=\sum_{|v|=m} f|_{[v]}\, b_v,
\]
where the restriction denotes the constant value. By
\eqref{eq:weightloss} the differences are summable in norm, with
bound $2^{-m-2}\delta\|f\|$ for the step from $m$ to $m+1$.
The resulting limit is positive on step functions, bounded by
$\|b\|+\delta$ in operator norm, and extends to a positive map $R$
on $C(K)$. In particular it is completely positive.

The bound on the constant function gives the first assertion of
\eqref{eq:support}. If $p(z)\in W_J$, the open sets along $z$
eventually lie inside $W_J$. For such a cylinder all subsequent
weights in its subtree belong to $\Phi(J)$. Functions supported on
a compact subset of $p^{-1}W_J$ are uniformly approximable by step
functions on finitely many such cylinders. This gives the second
assertion by density.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
For each instance of Lemma~\ref{lem:oneweight} put
$F(a)(z)=p(z)(a)$. This is a completely positive contraction and
$F(J)\subseteq\co(p^{-1}W_J)$. For a strictly positive element
$a\in I$, each state in $p(K)$ takes a strictly positive value on $a$.
Thus $F(a)\ge c1$ for some $c>0$ by compactness. It follows that
$R(1)$ is in the ideal generated by $RF(I)$.

Choose a countable join basis of nonzero ideals of $A$, using a
countable base of $\Prim A$. The case $A=0$ is immediate. For each
basis ideal $I$ choose a positive generator $b_I$ of $\Phi(I)$.
Use Lemma~\ref{lem:oneweight} with $b=b_I$ and $\delta=1/k$ for
all positive integers $k$. Enumerate the maps just obtained as
$F_n,R_n$ with spaces $K_n$, $n\ge1$. Put
\[
 C=\bigoplus_{n\ge1}^{c_0} C(K_n),\qquad
 F(a)=(2^{-n}F_n(a))_{n\ge1},\qquad
 R((f_n))=\sum_{n\ge1}\frac{2^{-n}R_n(f_n)}{1+\|R_n\|}.
\]
Both maps are completely positive contractions. For $a\in J_+$,
$RF(a)$ belongs to $\Phi(J)$ and dominates a positive scalar multiple
of each $R_nF_n(a)$. Hence $\Id(RF)(J)\subseteq\Phi(J)$ and
$\Id(RF)(J)$ contains each $\Id(R_nF_n)(J)$. For a basis ideal $I$
the latter ideals supply arbitrarily good approximations to $b_I$.
This gives equality on the basis and therefore everywhere. The finite
clopen partitions of each $K_n$ give the AF assertion.
\end{proof}

\subsection{Equivariant lifting and comparison}

Here we allow an upper semicontinuous action $U\mapsto B(U)$ in the
sense of \cite{Lift}, meaning that it preserves arbitrary joins.
Lower semicontinuity means preservation of arbitrary meets. In these
terms Gabe's Property (UBS) asks for a separable commutative algebra
$C$ with an upper semicontinuous action and a completely positive map
$R:C\to M(B)$ such that $B(U)=\cl{B R(C(U)) B}$, with closed linear
span understood.

\begin{corollary}\label{cor:ubs}
Every separable $B$ with an upper semicontinuous action has Property
\textup{(UBS)} with $C$ commutative AF and $R$ taking values in $B$.
\end{corollary}
\begin{proof}
Apply the preceding construction to the identity of $\Id(B)$. Write
$p_n$ for the resulting maps to the pure state space of $B$. Then
\[
 \Psi(J)=\bigoplus_n^{c_0}\co(p_n^{-1}W_J)
\]
preserves arbitrary joins and finite meets by the kernel description
of $W_J$. We have $F(J)\subseteq\Psi(J)$ and $R(\Psi(J))\subseteq J$.
Since $RF(J)$ generates $J$, we get $\Id(R)\Psi(J)=J$. This also
proves Property $(\Diamond)$ from the proof of
\cite[Proposition 5.5]{GabeO2}, as sought in Remark 5.6 there.
Take $C(U)=\Psi(B(U))$.
\end{proof}

\begin{corollary}\label{cor:compare}
Let $X$ be second-countable and $A,B$ separable algebras over $X$.
If $A$ is nuclear and continuous, the natural transformation
\[
 \KK(X;A,B)\longrightarrow E(X;A,B)
\]
is an isomorphism.
\end{corollary}
\begin{proof}
We may pass to the sobrification of $X$. This preserves the open
lattice with its countable base and hence the equivariance conditions
in both theories \cite[Section 2]{MN}, \cite[Section 2]{DM}.
We spell out the use of \cite[Theorem 6.2 and Remark 6.3]{Lift}.
For any $X$-extension with separable upper semicontinuous kernel,
Corollary~\ref{cor:ubs} verifies the kernel hypothesis of
\cite[Theorem 5.6(i)]{Lift}. Thus a nuclear equivariant completely
positive map from a separable exact lower semicontinuous algebra to
the quotient admits an equivariant completely positive lift.

Put $A_0=C_0(\mathbb R)\otimes A\otimes\K$ and similarly $B_0$.
An approximately equivariant asymptotic morphism induces an
equivariant homomorphism
\[
 A_0\longrightarrow C_b([0,\infty),B_0)/C_0([0,\infty),B_0).
\]
Use the action given by bounded functions with values in the
corresponding ideal and the quotient action. The kernel
$C_0([0,\infty),B_0)$ is separable and upper semicontinuous, and
$A_0$ remains continuous and nuclear \cite[Lemma 4.9]{Lift}.
The lifting statement gives an equivariant completely positive
representative $s_t$. The same applies to homotopies with
$C([0,1],B_0)$ in place of $B_0$.

To normalize, let $u(t)$ traverse successive segments of a positive
contractive approximate identity of $A_0$ slowly enough that
$\limsup_t\|s_t(u(t)^2)\|\le1$. This is possible since the family
is uniformly bounded and asymptotically contractive uniformly on
each fixed compact segment of squares. Replace $s_t(a)$ by
\[
 \frac{s_t(u(t)a u(t))}{\max(1,\|s_t(u(t)^2)\|)}.
\]
The maps are now contractive, remain equivariant and differ from the
original maps by a function vanishing at infinity for each $a$.
For homotopies, the new endpoints are asymptotically equal to the
prescribed completely positive contractions and can be joined to
them by straight lines. Thus the equivariant completely positive
contractive homotopy classes compute $E(X;A,B)$. They compute
$\KK(X;A,B)$ by \cite[Theorem 5.2]{DM}.
\end{proof}

\section{Realizing a complete sublattice}\label{sec:toe}

We use a correspondence to turn a family of constraints on ideals
into the exact ideal lattice of a larger algebra. The ordinary summands
in the next construction are useful twice. They detect ideals by
compression, and they survive upon passing to a quotient.

\subsection{The ideal calculation}

Let $D$ be a separable \Cs-algebra and $(\phi_i)$ a finite or countable
family of completely positive contractions $D\to D$. For each $i$
complete $D\odot D$, modulo null vectors, for the $D$-valued inner
product
\[
 \langle a\otimes b,c\otimes d\rangle=b^*\phi_i(a^*c)d.
\]
The actions on the outer factors give a correspondence $E_i$.
Complete positivity gives positivity of the form and boundedness of
the left action, by applying the matrix amplification to the inequality
$[a_j^*d^*d a_k]\le\|d\|^2[a_j^*a_k]$. Form
\[
 E=\ell^2(\NN,D)\oplus\bigoplus_i E_i
\]
with ordinary left multiplication on the first summand. The action
on $E$ is nondegenerate, as one sees on elementary vectors.

Write $\T_E$ for the Toeplitz algebra. We use the faithful universal
Fock representation on
$\F=D\oplus E\oplus E^{\otimes 2}\oplus\cdots$
\cite[Proposition 6.5]{Katsura}, with tensor products of modules
taken over $D$. Denote creation by $S_\xi$ and identify $D$ with its
coefficient copy. The relations are
\[
 S_\xi^*S_\eta=\langle\xi,\eta\rangle,\qquad
 a S_\xi=S_{a\xi},\qquad S_\xi a=S_{\xi a}.
\]
For longer tensors use $S_{\xi_1\otimes\cdots\otimes\xi_k}=
S_{\xi_1}\cdots S_{\xi_k}$. The algebra is separable. By
\cite[Theorems 7.1 and 7.2]{Katsura} it is exact, respectively nuclear,
exactly when $D$ is.

\begin{proposition}\label{prop:toe}
Intersection with $D$ identifies $\Id(\T_E)$ in order with
\[
 \{J\in\Id(D):\phi_i(J)\subseteq J\text{ for all }i\}.
\]
The inverse is ideal generation. Vacuum compression is a conditional
expectation $Q:\T_E\to D$ taking every ideal onto its intersection
with $D$.
\end{proposition}
\begin{proof}
For $J\in\Id(D)$ the condition in the proposition is equivalent to
$JE\subseteq EJ$, with closed spans understood. Indeed $EJ$ consists
of vectors whose inner product with themselves is in $J$. Apply the
formula for the inner product on elementary vectors for one direction.
For the converse take $a\in J$ and observe that
$b^*\phi_i(a^*a)b\in J$ for all $b\in D$, then use an approximate
identity. If $H\triangleleft\T_E$ and $J=H\cap D$, then
$S_\xi^*aS_\eta=\langle\xi,a\eta\rangle\in J$ for $a\in J$.
This proves invariance.

For invariant $J$ the quotient $E/EJ$ is a correspondence over $D/J$,
and the universal relations give
\begin{equation}\label{eq:quotient}
 \T_E/\gen{J}{\T_E}\cong\T_{E/EJ}.
\end{equation}
Indeed the quotient correspondence gives a representation killing $J$.
In the other direction $S_{\xi b}$ vanishes modulo the generated
ideal for $b\in J$, so the generators there define a Toeplitz
representation of $E/EJ$. The two maps are inverse on the generators.
In particular $\gen{J}{\T_E}\cap D=J$ by faithfulness on coefficients.

Compression to degree zero takes values in $D$. On normally ordered
words it is the identity on coefficients and zero if any creation
or creation adjoint occurs. These words span a dense subspace by the
relations. Thus compression defines the claimed expectation $Q$.
For $b\in D$ let $S_n(b)$ create $b$ in the $n$-th ordinary copy.
For every $t\in\T_E$,
\begin{equation}\label{eq:vac}
 \lim_{n\to\infty}S_n(b)^*tS_n(b)=b^*Q(t)b
 \quad\text{in norm}.
\end{equation}
For coefficients the equality holds at every $n$. For a normally
ordered word with at least one creation or adjoint, approximate the
outermost corresponding vector by one of finite support in the direct
sum. Orthogonality makes the compression zero for all sufficiently
large $n$. The uniform bound $\|S_n(b)\|\le\|b\|$ gives
\eqref{eq:vac} by density.

It follows from \eqref{eq:vac} and an approximate identity that
$Q(H)=H\cap D$. If $H\cap D=0$, take $t\in H$ and apply this to
$S_\mu^*tS_\nu$ for arbitrary tensor words, allowing an empty word
to represent the identity multiplier. All matrix coefficients of
$t$ between vectors $S_\mu a,S_\nu b$ from the vacuum vanish.
Such vectors span densely, so $t=0$. The quotient in
\eqref{eq:quotient} still has infinitely many ordinary summands.
Applying the same argument there to the image of $H$ for $J=H\cap D$
proves $H=\gen{J}{\T_E}$.
\end{proof}

\begin{corollary}\label{cor:lattice}
Let $L\subseteq\Id(D)$ be closed under arbitrary joins and meets,
including the empty ones. There is a separable Toeplitz algebra
$T\supseteq D$ as above whose ideals intersect $D$ in exactly $L$,
each occurring once. For $I\in\Id(D)$, $\gen{I}{T}\cap D$ is the
least member of $L$ containing $I$.
\end{corollary}
\begin{proof}
The least-majorant map is left adjoint to the inclusion $L\to\Id(D)$.
Since joins in $L$ are ambient joins, the resulting closure operator
on $\Id(D)$ preserves all joins. Use Theorem~\ref{thm:positive} to
realize it by a single completely positive contraction. Invariance
means precisely that an ideal is fixed by the closure operator.
Now apply Proposition~\ref{prop:toe}.
\end{proof}

\subsection{The class of the coefficient inclusion}

Suppose $D$ is an algebra over $X$, with ideals $D(U)$ invariant
under the maps used above, and that $T=\T_E$ is an algebra over $X$
with $T(U)=\gen{D(U)}{T}$. We adapt Pimsner's Toeplitz rotation
to these ideals, following \cite[proof of Proposition C.16 and the discussion
after Proposition 8.7]{Katsura}. We use the
equivariant cycle convention of \cite[Section 12]{GabeInf}: a left
representation of $T$ on a Hilbert $D$-module $M$ must satisfy
$T(U)M\subseteq M D(U)$ for every $U$.

\begin{lemma}\label{lem:rotate}
The inclusion $\iota:D\to T$ is a $\KK(X)$-equivalence.
\end{lemma}
\begin{proof}
Let $\lambda$ be the Fock representation, and $\lambda'$ the
representation zero on degree zero and given by the Toeplitz pair
on the positive degrees. For the latter, restrict creation to positive
degrees and then take its adjoint there. The representations differ
by compact operators. On coefficients the difference is multiplication
on $D$, and on creation operators it is the compact map $b\mapsto\xi b$
from $D$ to $E$, extended by zero. Compactness follows by approximating
$\xi$ by $\xi e$ along a positive contractive approximate identity.

The relation $D(U)E\subseteq E D(U)$ passes to all tensor powers.
It follows that both representations send $T(U)\F$ into $\F D(U)$,
since $D(U)$ generates $T(U)$ and adjointable module maps preserve
$\F D(U)$. The pair therefore defines a class $z\in\KK(X;T,D)$
using the graded double of $\F$ and the flip. Restriction along $\iota$
cancels the equal positive-degree parts and leaves the identity class
on the vacuum.

For the other product tensor on the right by $T$ using $\iota$.
Degree zero becomes $T$ because an approximate identity for $D$
acts nondegenerately on $T$, as follows from the bimodule relations
and nondegeneracy on $E$. In the first representation leave coefficients
and creation on positive degrees fixed. Replace creation from degree
zero by
\begin{equation}\label{eq:rotate}
 b\ \longmapsto\ (\sin\theta)\,S_\xi b
       \ \oplus\ (\cos\theta)\,\xi\otimes b
 \quad\text{in }T\oplus (E\otimes_D T),\qquad
 0\le\theta\le\pi/2.
\end{equation}
This range is orthogonal to the range of creation from positive
degrees. The squared coefficients sum to one, giving the inner-product
relation, and both terms respect the bimodule relations. Thus we have
a homotopy of representations. The change is compact since
$S_\xi\in T$ and the inclusion $D\to\mathcal L(T)$ takes values in
$\K(T)$. Equivariance holds on $D(U)$ and hence on the ideal it
generates. At the endpoint the first representation is the identity
on $T$ plus the positive-degree part of the second representation.
The pair gives the identity class, proving the lemma.
\end{proof}

\subsection{Proofs of the realization theorems}

\begin{proof}[Proof of Theorem~\ref{thm:tight}]
Use the map $\pi:P\to X$ from Section~\ref{sec:open} and set
\[
 D=A\oplus \co(P),\qquad D(U)=A(U)\oplus\co(\pi^{-1}U).
\]
If the action on $A$ is already injective, simply use $D=A$.
The action on $D$ is an order embedding preserving all joins and meets.
Hence $L=\{D(U):U\in\Op(X)\}$ satisfies Corollary~\ref{cor:lattice}.
Take the resulting $T$ with action $T(U)=\gen{D(U)}{T}$.
The corollary shows that this action is tight, and computing the
least majorant for ideals in $A$ gives both ideal identities in the
statement. Projecting $Q$ to $A$ gives the equivariant retraction.
Its composition with $j$ in the other order is a conditional
expectation onto $j(A)$ for $A\ne0$.

By the height contraction, $A\to D$ is an $X$-homotopy equivalence.
Lemma~\ref{lem:rotate} gives the desired equivalence for $j$.
The permanence statements follow from those for $T$ and $D$,
since the added summand is commutative. For $D=A$ the coefficient
inclusion is nondegenerate.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:range}]
Apply Theorem~\ref{thm:tight} to $A=0$. We obtain a separable nuclear
algebra with open lattice $\Op(X)$. The lattice identifies the spaces:
in a sober space the completely prime filters of opens are the
neighbourhood filters of points, by the argument of
Lemma~\ref{lem:decode}. For any separable \Cs-algebra the primitive
space is sober and Dini, either by the classical necessity result
\cite{Kir06,STW} or by the prime-space argument below in
Section~\ref{sec:prime}. This proves all the equivalences.
\end{proof}

One feature of the zero-input construction will be used later.
The coefficient inclusion $\co(P)\to T$ satisfies
\begin{equation}\label{eq:point}
 T(U)\cap\co(P)=\co(\pi^{-1}U),\qquad
 \gen{\co(W)}{T}=T(\pi W)\quad(W\subseteq P\text{ open}).
\end{equation}
The second formula uses openness of $\pi$ to compute the least
majorant.

\begin{corollary}\label{cor:stable}
Every separable nuclear continuous algebra over a Dini space $X$
has, up to $X$-isomorphism, a unique stable separable nuclear
$\Op_\infty$-absorbing tight representative in its $\KK(X)$-class.
\end{corollary}
\begin{proof}
Use $T\otimes\Op_\infty\otimes\K$ in Theorem~\ref{thm:tight}.
The simple nuclear tensor factor preserves the ideal lattice.
The corner map $t\mapsto t\otimes 1\otimes e_{11}$ is a
$\KK(X)$-equivalence by the exterior product with the unit
$\KK$-equivalence $\CC\to\Op_\infty$ and Morita equivalence.
Uniqueness is \cite[Theorem G]{GabeInf}.
\end{proof}

\begin{corollary}\label{cor:alex}
For a Dini space $X$ the following are equivalent.
\begin{enumerate}
\item $X$ is Alexandrov, that is, each point has a least open neighbourhood.
\item Every separable nuclear algebra over $X$ is $\KK(X)$-equivalent
to a tight separable nuclear algebra.
\item Every scalar algebra $\CC_x$ supported at one point $x\in X$
is $\KK(X)$-equivalent to some tight separable algebra.
\end{enumerate}
\end{corollary}
\begin{proof}
On an Alexandrov space every intersection of opens is open, so
inverse image under a structure map preserves all meets. This gives
(i) $\Rightarrow$ (ii) by Theorem~\ref{thm:tight}, and (ii) gives (iii).
If $x$ has no least neighbourhood, put
$V=\intr\bigcap_{U\ni x}U$. Then $x\notin V$. For a tight $T$, any
cycle $(M,\varphi,F)$ from $\CC_x$ to $T$ over $X$ satisfies
\[
 \langle \xi,\varphi(1)\xi\rangle\in
 \bigcap_{U\ni x}T(U)=T(V)\qquad(\xi\in M).
\]
Upon restriction to the closed subset $X\setminus V$ the representation
on $M/M T(V)$ vanishes. Thus every such class restricts to zero.
Restriction preserves products and identities, whereas the restricted
source still has underlying algebra $\CC$ and has nonzero identity
class after forgetting the action. This excludes an equivalence.
\end{proof}

\subsection{Continuous group actions}

Let $G$ be a second-countable locally compact Hausdorff group
acting continuously on $X$. An action $\alpha$ on an algebra over
$X$ is compatible if $\alpha_g(A(U))=A(gU)$ for all $g,U$.
Actions on algebras are point-norm continuous.

\begin{proposition}\label{prop:actions}
If $A$ in Theorem~\ref{thm:tight} carries a compatible $G$-action,
one can choose $T$, $j$ and the retraction there so that $T$ carries
a compatible $G$-action and both maps are $G$-equivariant.
The embedding is also a $\KK^G$-equivalence.
\end{proposition}
\begin{proof}
Replace $P$ in the proof by $G\times P$ with translation on the
first coordinate and structure map $(g,p)\mapsto g\pi(p)$.
This is an equivariant continuous open surjection, since the image
of an open rectangle is a union of translates of an open set.
Height scaling commutes with translation. Thus $D$ carries a
compatible action, again denoted $\alpha$. For injective action
of the open lattice we may still use $D=A$.

Let $\phi:D\to D$ be the completely positive contraction realizing
the closure operator of Corollary~\ref{cor:lattice}. Its invariant
ideals $L=\{D(U)\}$ are permuted by $G$. We incorporate the whole
orbit of $\phi$ into one correspondence. Let $E_\phi$ be the module
of Section~\ref{sec:toe} for this map alone, before adding ordinary
copies. Complete $C_c(G,E_\phi)$ for
\[
 \langle\xi,\eta\rangle
   =\int_G\alpha_h(\langle\xi(h),\eta(h)\rangle)\,dh,\qquad
 (a\xi b)(h)=\alpha_{h^{-1}}(a)\xi(h)\alpha_{h^{-1}}(b),
\]
using left Haar measure. These formulas give a correspondence $M$.
Indeed, positivity follows by integration of Gram matrices, the
left action is adjointable with norm bound $\|a\|$, and a contractive
approximate identity acts nondegenerately by dominated convergence.
The module norm is bounded by the scalar $L^2$-norm of the pointwise
norms, giving separability and strong continuity of left translation
$\xi(h)\mapsto\xi(g^{-1}h)$. A change of variables gives covariance
for both actions and the inner product.

For an ideal $J\triangleleft D$ we claim
\[
 JM\subseteq MJ
 \quad\Longleftrightarrow\quad
 \alpha_{h^{-1}}(J)E_\phi\subseteq E_\phi\alpha_{h^{-1}}(J)
 \quad\text{for every }h\in G.
\]
For the forward implication take $a\in J$, $v\in E_\phi$ and
$\xi(h)=f(h)v$ with $f\in C_c(G)$. The integral giving
$\langle a\xi,a\xi\rangle$ vanishes modulo $J$. Its integrand
modulo $J$ is continuous and positive, hence vanishes everywhere
by testing against states and using full support of Haar measure.
Take $f$ nonzero at the specified $h$. The converse follows
by integration. The right side is equivalent to $J\in L$ by
the case $h=1_G$ and the fact that $G$ permutes $L$.

Use $E=\ell^2(\NN,D)\oplus M$ with the componentwise action on
the ordinary copies. The proof of Proposition~\ref{prop:toe} from
the condition $JE\subseteq EJ$ onward applies verbatim, as does
Lemma~\ref{lem:rotate}. Covariance induces the action on $\T_E$
by universality, with continuity on the generating coefficients
and creation operators. It preserves the vacuum compression in
the sense that $Q$ intertwines the actions. Projection onto $A$
also intertwines them. Finally the ideal generated by $D(U)$ is
sent to that generated by $D(gU)$, as required.

For the $\KK^G$ assertion, as in \cite[Section 2]{Meyer}, use the
diagonal action on tensor powers
and the resulting action on Fock space, with $\alpha$ on the vacuum.
The two representations in Lemma~\ref{lem:rotate} are equivariant
and the flip is invariant. Both terms in \eqref{eq:rotate} transform
by replacing $\xi$ and $b$ by their translates, so the homotopy
is equivariant as well. These cycles give inverse classes in
$\KK^G$ for the coefficient inclusion. The height contraction
is equivariant, which proves the assertion for $j$.
\end{proof}

For $A=0$ this realizes the given action on the primitive space.
Tensor with the trivial action on $\Op_2\otimes\K$ and use
\cite[Theorem 6.13]{GabeO2} with the specified homeomorphism of
primitive spaces to transport the action to any stable separable
nuclear $\Op_2$-absorbing representative.

\section{Prime spectra at the first uncountable cardinal}\label{sec:prime}

For a \Cs-algebra $A$ write $\Prime A$ for its proper prime ideals.
Thus $P\in\Prime A$ if $I\cap J\subseteq P$ implies $I\subseteq P$
or $J\subseteq P$ for closed two-sided ideals. The opens are
$O_I=\{P:I\nsubseteq P\}$, $I\in\Id(A)$. The primitive ideals form
a subspace. In this section density and weight refer to the minimum
cardinalities of a norm-dense set and a topological base, respectively.

\subsection{Necessary conditions and automatic primitive points}

\begin{proposition}\label{prop:auto}
The space $\Prime A$ is locally quasi-compact, sober and $T_0$, and
its weight is at most the maximum of $\aleph_0$ and the density of $A$.
If the closure of $P\in\Prime A$ has countable $\pi$-weight, then
$P$ is primitive.
\end{proposition}
\begin{proof}
The map $I\mapsto O_I$ preserves arbitrary joins and finite meets by
primeness. It reflects order since primitive ideals separate ideals.
Thus $\Op(\Prime A)\cong\Id(A)$, and the same holds on passing to
the primitive subspace. The space is $T_0$ by definition. A nonempty
irreducible closed set has complement $O_P$ with $P$ a prime element
of this lattice. It is precisely the closure of $P$.

At $P\in O_I$ take $a\in I_+$ with $\|a+P\|>t>0$. The strict
superlevel at $t$ is the open for the ideal of $(a-t)_+$. The weak
superlevel is compact and contained in $O_I$. In fact if the ideals
of an open cover of the weak superlevel generate $J$, then
$\|a+J\|<t$, since a nonzero quotient norm of a positive element is
attained in an irreducible representation of the quotient. Hence this
strict inequality holds for some finite subsum of the covering ideals,
giving a finite subcover. Approximating $a$ by positive elements of
a fixed dense family and varying rational thresholds gives the weight
bound. More explicitly, for $b$ within $\delta<\|a+P\|/3$ of $a$,
choose a rational threshold between $\delta$ and $\|a+P\|-\delta$.
The resulting strict superlevel contains $P$ and is inside $O_I$.

For the last assertion pass to $A/P$, whose prime space is the
closure of $P$. There are now nonzero ideals $J_n$, $n\ge1$, such
that each nonzero ideal contains some $J_n$. Each $J_n$ is essential
by primeness. Construct positive contractions $a_n\in J_n$ of norm
one with $a_na_{n+1}=a_{n+1}$, keeping a nonzero positive $b_n$
with $a_nb_n=b_n$. Start with a positive norm-one element of $J_1$,
apply a continuous function vanishing at zero and equal to one near
one, and choose a smaller nonzero bump in the plateau for $b_1$.
As $b_n J_{n+1} b_n\ne0$, repeat this operation on a normalized
positive element of that subspace. This gives the required relations.
In the compact quasi-state space the faces
$\{\omega:\omega(a_n)=1\}$ are nonempty and decreasing. An extreme
point of their intersection is a pure state whose GNS kernel contains
no $J_n$. Its GNS representation is therefore faithful.
\end{proof}

In particular, for separable $A$ every prime is primitive. This also
supplies the necessity used in Theorem~\ref{thm:range}. A countable
local base at a point $x$ restricts to a family refining every nonempty
open in $\cl{\{x\}}$, since all these opens contain $x$.

\subsection{An extension lemma for states}

The objective at each step is to embed one separable algebra into
another with prescribed action on ideals. A state from the old algebra
may extend to a state on a specified primitive quotient of the new
algebra. To continue through a limit ordinal we need a pure extension
with exactly the intended GNS kernel. We achieve this by enlarging the
new algebra without changing its ideal lattice.

Let $Y$ be Dini and use the zero-input model of
\eqref{eq:point}, tensored with $\Op_\infty\otimes\K$. Denote the
resulting separable nuclear stable $\Op_\infty$-absorbing algebra by
$B$, and the coefficient inclusion followed by the corner map by
$k:\co(P)\to B$. We then have
\begin{equation}\label{eq:corner}
 k^{-1}B(U)=\co(\pi^{-1}U),\qquad
 \gen{k(\co(W))}{B}=B(\pi W).
\end{equation}
Write $P_y=B(Y\setminus\cl{\{y\}})$ for $y\in Y$. For $p\in\pi^{-1}(y)$
evaluation at $p$ extends along $k$ to a pure state $\eta_p$ of $B$
with GNS kernel $P_y$. Indeed, it factors through the coefficient
image in $B/P_y$ by \eqref{eq:corner}. Choose a pure state extension
there, using the extreme-point theorem for the face of extensions
in the quasi-state space. The resulting kernel contains $P_y$.
Any strictly larger ideal has open set containing $y$, and therefore
contains the image of a function nonzero at $p$ by \eqref{eq:corner}.
This proves equality.

\begin{lemma}\label{lem:pure}
For any countable family $(y_i,\rho_i)$, where $\rho_i$ is a state of
$B$ vanishing on $P_{y_i}$, there is a separable nuclear algebra
$C\supseteq B$ such that ideal generation is an order isomorphism
$\Id(B)\to\Id(C)$ and each $\rho_i$ extends to a pure state of $C$
with GNS kernel $\gen{P_{y_i}}{C}$.
\end{lemma}
\begin{proof}
Choose $p_i$ over $y_i$ by surjectivity. First obtain a completely
positive contraction $\psi_i:B\to\co(P)$ with
\[
 \ev_{p_i}\psi_i=\rho_i,\qquad
 \psi_i(B(U))\subseteq \co(\pi^{-1}U)\quad(U\in\Op(Y)).
\]
For this take a compact neighbourhood $K$ of $p_i$ in $P$.
The map $B(U)\mapsto\co(K\cap\pi^{-1}U)$ preserves arbitrary joins.
By \cite[Lemma 5.2]{GabeO2} the carrier assigning to $z\in K$ the
quasi-states annihilating $P_{\pi(z)}$ is lower semicontinuous.
Indeed the largest ideal whose image vanishes at $z$ is $P_{\pi(z)}$.
Replace the value at $p_i$ by $\{\rho_i\}$. For any weak star open
set the set of points whose values meet it either stays unchanged
or loses the closed singleton $\{p_i\}$. The modified carrier thus
still admits a continuous selection by Michael's theorem in
\cite[Theorem 5.1]{GabeO2}. Multiply the selected functionals by a
positive contractive cutoff supported in the interior of $K$ equal
to one at $p_i$, and extend by zero. Evaluation on $b\in B$ gives
the required $\psi_i(b)$.

Apply Proposition~\ref{prop:toe} over $B$ with $\phi_i=k\psi_i$.
They preserve every ideal by \eqref{eq:corner}, so $C=\T_E$ has
the asserted ideal lattice. Let $(\sigma_i,H_i,\zeta_i)$ be the
GNS triple of $\eta_{p_i}$. The representation of $C$ on
$\F\otimes_{\sigma_i} H_i$ is irreducible. The vacuum copy of $H_i$
is the common kernel of the creation adjoints, since the positive
levels are spanned densely by created vectors. An operator in the
commutant and its adjoint preserve the vacuum. On that subspace the
operator commutes with $\sigma_i(B)$ and hence is scalar. The
vacuum generates, giving the claim. The kernel intersects $B$ in
$P_{y_i}$ by the vacuum restriction and the inclusion
$P_{y_i}\F\subseteq\F P_{y_i}$. Thus it is $\gen{P_{y_i}}{C}$.

It remains to select a vector implementing $\rho_i$ on $B$.
For a positive contractive approximate identity $(u_n)$ in $B$
take the vectors in the first tensor level given by
\[
 \xi_n=(u_n\otimes u_n)\otimes_{\sigma_i}\zeta_i
       \quad\text{in }E_i\otimes_{\sigma_i} H_i .
\]
For $b\in B$ or $b=1$ in the unitization their mixed coefficients are
\[
 \langle\xi_m,b\xi_n\rangle
 =\eta_{p_i}\bigl(u_m\phi_i(u_m b u_n)u_n\bigr)
 =\rho_i(u_m b u_n)+o(1).
\]
The error tends to zero as $m,n\to\infty$ since
$\sigma_i(u_n)\zeta_i\to\zeta_i$ and $\eta_{p_i}\phi_i=\rho_i$.
With $b=1$ this proves norm convergence to a unit vector. The
other coefficients give the desired restriction, and a unit vector
in an irreducible representation defines a pure state.
\end{proof}

\subsection{Countable pieces of the open lattice}

Let $X$ now be locally quasi-compact, sober and $T_0$, of weight at
most $\aleph_1$. Write $V\ll W$ if every open cover of $W$ covers
$V$ by finitely many members. In a complete lattice $a\ll b$ means
that if $b\le\bigvee S$, then $a$ lies below the join of a finite
subset of $S$. These conventions agree for open sets. A frame is a
complete lattice in which finite meets distribute over arbitrary joins.
It is continuous if each element is the join of elements way below it.

Our countable stages will be generated under unions by countably many
opens. The meet of two of these opens inside a stage can be smaller
than their intersection in $X$. We arrange distributivity by finite
cover refinements, and arrange genuine point evaluations only for the
points already prescribed.

\begin{lemma}\label{lem:frames}
Given $S\subseteq X$ of cardinality at most $\aleph_1$, there are
increasing families $L_\alpha\subseteq\Op(X)$, $\alpha<\omega_1$,
closed under arbitrary unions, with the following properties.
\begin{enumerate}
\item Each $L_\alpha$ is order isomorphic to the open lattice of
a Dini space. The way-below relation agrees with the ambient one.
\item At each limit $\lambda\le\omega_1$, $L_\lambda$ is generated
under unions by the earlier stages, with $L_{\omega_1}=\Op(X)$.
\item There are increasing countable $S_\alpha$ exhausting $S$,
formed by union at limits. For each $x\in S_\alpha$, evaluation
at $x$ is a point of $L_\alpha$, that is, the opens in $L_\alpha$
containing $x$ form a completely prime filter.
\end{enumerate}
\end{lemma}
\begin{proof}
First choose a base of $\sigma$-compact opens of size at most
$\aleph_1$. For two members $V,W$ of an initial base with
$V\subseteq K\subseteq W$ for a compact $K$, choose a
$\sigma$-compact open between them. To do so repeatedly enlarge $K$
to a compact neighbourhood inside $W$ and take the union. This uses
finite covers by compact neighbourhoods. Local quasi-compactness
ensures that the chosen opens form a base. The same argument on
successive finite unions of compact pieces shows that each
$\sigma$-compact open is a countable union of $\sigma$-compact
opens way below it.

Construct countable families $D_\alpha$ of $\sigma$-compact opens,
including $\varnothing$, closed under finite unions and increasing
by union at limits. Start with $S_0=\varnothing$. At each successor
include the next base element and activate the next point of $S$
if available, retaining earlier choices. At zero and each successor
close the family in countably many rounds under the following rules.
\begin{enumerate}
\item For $V$ in the family include a sequence of members way below
$V$ covering $V$.
\item For $V'\ll V\subseteq W_1\cup\cdots\cup W_k$ among members
include $T_i\subseteq V\cap W_i$ covering $V'$ jointly. Use a finite
subcover of $V'$ by $\sigma$-compact basic opens in the indicated
intersections, taking unions for each $i$.
\item For each active $x$ include a neighbourhood, and whenever
$x\in V\cap W$ for two members include a neighbourhood of $x$ in
the intersection.
\end{enumerate}
Each round has only countably many requests. All rules persist at
limits because the triggers use finitely many members and points.

Take $L_\alpha$ to consist of all unions from $D_\alpha$. Its meets
are the largest stage unions contained in the intersections. To
distribute a meet with $U$ over a join $\bigvee_i W_i$, take
$V\in D_\alpha$ contained in $U$ and in the union. For successive
approximants $V''\ll V'\ll V$ from (i), cover $V'$ by finitely many
members of $D_\alpha$ each inside an individual $W_i$. Rule (ii)
applied to $V''\ll V'$ then covers $V''$ by stage opens inside
both $U$ and individual $W_i$. Such $V''$ cover $V$, proving the
frame law. Rule (i) gives continuity. If $a\ll_{L_\alpha} b$, then
$a$ lies below a finite union of the ambient approximants way below
$b$ from (i), so $a\ll b$. The converse follows from actual unions.
Rule (iii) makes each active evaluation a point. The limit assertion
follows from the construction of $D_\alpha$.

We include the passage from these frames to spaces.
Let $L=L_\alpha$ and give the completely prime filters the opens
$\widehat a=\{p:a\in p\}$ for $a\in L$.
A Scott-open filter $F$ omitting $b$ extends to a completely prime
filter omitting $b$. Indeed, Scott openness means that membership
of a directed join forces membership of some term. By Zorn's lemma
there is a maximal $c\ge b$ outside $F$. If $s,t\nleq c$, then
$c\vee s,c\vee t\in F$, so $c\vee(s\wedge t)\in F$ by distributivity.
Thus $\{s:s\nleq c\}$ is the required completely prime filter.

For $0\ne u\ll v$ choose $v_0=v$ and $u\ll v_{n+1}\ll v_n$ by
interpolation. To see interpolation directly, express $v_n$ as a
join of $w\ll v_n$ and each $w$ as a join of $z\ll w$. Finitely
many of the $z$ cover $u$. The join of their corresponding $w$ works.
The upward closure of the sequence $(v_n)$ is a Scott-open filter.
The set of points extending it lies between $\widehat u$ and
$\widehat v$ and is compact. In fact any covering join belongs to
the filter by the extension argument, so a finite subjoin does.
If $v\nleq b$, choose $u\ll v$ with $u\nleq b$. The filter just
constructed omits $b$ and gives a point separating $v$ from $b$.
Thus $L$ is exactly the open lattice, and the compact sets above
give local quasi-compactness. The family $D_\alpha$ gives a countable
base. Distinct filters are distinguished by opens, and the opens
meeting any nonempty irreducible closed set define its generic point.
\end{proof}

\subsection{Passing through the ordinals}

\begin{proof}[Proof of Theorem~\ref{thm:omega}]
Proposition~\ref{prop:auto} gives necessity. For sufficiency choose
the families of Lemma~\ref{lem:frames}. Construct an increasing
system of separable nuclear algebras $A_\alpha$ with
$\Id(A_\alpha)\cong L_\alpha$ for $\alpha<\omega_1$.
The connecting maps are embeddings, and their \emph{covariant} maps
on ideals (generation in the larger algebra) are stage inclusions.
For $x\in S_\alpha$ denote by $P_x^\alpha$ the prime corresponding
to the largest stage union omitting $x$. We also choose compatible
pure states at each such point with GNS kernel $P_x^\alpha$.

At stage zero use Theorem~\ref{thm:range}. At a successor choose
$B$ as in \eqref{eq:corner} for the space of $L_{\alpha+1}$.
By \cite[Theorem 6.1]{GabeO2} the inclusion
$L_\alpha\to L_{\alpha+1}$ lifts to a homomorphism $A_\alpha\to B$.
Indeed the source is separable and exact, the target is separable,
nuclear and $\Op_\infty$-absorbing, and the map on ideals preserves
zero, joins and compact containment by Lemma~\ref{lem:frames}.
It reflects zero, so the homomorphism is injective.

For each previously active $x$, write $y$ for its evaluation point
at the new stage. The inverse image of $P_y$ in $A_\alpha$ is
$P_x^\alpha$, since an old ideal generates an ideal inside $P_y$
exactly when its label omits $x$. The old state therefore extends
through $B/P_y$ by state extension from the image of
$A_\alpha/P_x^\alpha$. For each newly active point choose any state
through its quotient. Apply Lemma~\ref{lem:pure} to this countable
family, taking the resulting $C$ as $A_{\alpha+1}$. The new pure
states have the required kernels and restrictions.

At each limit $\lambda\le\omega_1$ take $A_\lambda$ to be the norm
closure of the increasing union. To check the ideal lattice, for
$U\in L_\lambda$ let $J(U)$ be the ideal generated by all earlier
ideals labelled by subsets of $U$. These ideals are directed by
passing to common stages and generating ideals there. Their union
is an ideal in the algebraic union of the stages, so $J(U)$ is its
closure.

Suppose an earlier ideal $I$ with label $V$ is contained in $J(U)$.
Approximate $a\in I_+$ within $\epsilon>0$ by an element of an
ideal with label inside $U$ at a common later stage below $\lambda$.
Passing to the quotient there shows that $(a-\epsilon)_+$ belongs
to that ideal. The ideal generated by this cutdown at the stage of
$I$ thus has label contained in $U$, by compatibility of the maps
on ideals. Taking joins gives $V\subseteq U$. The converse is
immediate from the definition of $J(U)$.

Every ideal $H$ of $A_\lambda$ is generated by its intersections
with earlier stages. Indeed, approximate $a\in H_+$ within $\epsilon$
by an earlier positive $b$. Then $(b-\epsilon)_+\in H$ and is within
$2\epsilon$ of $a$. Write $U$ for the union of the labels of these
intersections. Given any earlier label $V\subseteq U$, each stage
approximant $V'\ll V$ is covered by finitely many of the intersection
labels because compact containment agrees with the ambient one.
Passing to a common stage shows that the ideal of $V'$ lies in $H$.
Taking joins at the stage of $V$ proves $J(U)\subseteq H$, and the
opposite inclusion follows from the intersection description.
Since earlier labels generate $L_\lambda$ by joins, this proves
the order isomorphism and its compatibility with the preceding stages.

For each active $x$ the compatible states extend by density to a state
on the limit. Any convex decomposition restricts to a decomposition
into states on each stage after activation, since the restriction has
norm one. Thus the limit state is pure. Its GNS kernel intersects
each such stage in $P_x^\alpha$. In fact elements of $P_x^\alpha$
remain in all subsequent kernels, so annihilate the dense union
of cyclic subspaces. The reverse inclusion follows from the cyclic
subspace of the stage itself. The preceding ideal calculation now
identifies the limit kernel with the prime labelled by $x$.

Each proper limit before $\omega_1$ is separable and nuclear, so
the recursion continues. The final algebra is nuclear of density
at most $\aleph_1$. Its ideal lattice is $\Op(X)$, hence its prime
space is $X$ by sobriety. Proposition~\ref{prop:auto} gives the
remaining automatic points.
\end{proof}

\begin{remark}
Theorem~\ref{thm:omega} gives a nuclear realization of the whole
ideal lattice of every \Cs-algebra of density at most $\aleph_1$.
The countability requirement in the state extension step keeps each
proper stage separable. It leaves open whether one can realize $X$
itself as the primitive space at this density when more than
$\aleph_1$ point closures have uncountable $\pi$-weight.
\end{remark}

\end{document}